\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\lh}{\operatorname{lh}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\PP}{\mathbb P}

\newcommand{\RO}{\operatorname{RO}}
\hypersetup{pdftitle={Special centering in closed presentations of generalized Cohen forcing},pdfauthor={Y. T. Miah}}
\title[Closed presentations of generalized Cohen forcing]{Special centering in closed presentations of generalized Cohen forcing}
\author{Y. T. Miah}
\date{24 December 2026}

\begin{document}
\begin{abstract}
For every uncountable cardinal $\kappa$ with $\kappa^{<\kappa}=\kappa$,
we construct a separative atomless partial order that is
$<\kappa$-closed and $\kappa$-centered but is not $\kappa$-specially
centered in Schilhan's sense. Every centered cover fails the special
lower-bound requirement already for a pair of decreasing sequences.
The order has a dense $<\kappa$-closed suborder of size $\kappa$
that is specially centered and is isomorphic to a dense suborder of $2^{<\kappa}$.
The larger presentation can have size $\kappa^+$, the least possible.
We also characterize which of
Ros{\l}anowski's colouring orders admit special covers: on each fixed
order, a cover handling pairs exists if and only if a cover with
canonical lower bounds exists. These older orders have a generalized
Cohen factor, but each has Boolean density $\kappa^+$ rather than
$\kappa$.
\end{abstract}
\maketitle

\section{Centering and simultaneous lower bounds}

Bell characterized the pseudointersection number $\mathfrak p$ by
filters meeting families of dense sets in $\sigma$-centered orders
\cite{Bell1981}. In seeking its uncountable analogue, Schilhan imposed
an additional condition on the centered cover
\cite[Theorem~4.3]{Schilhan2019}. Schilhan's positive examples include generalized Hechler and Mathias
forcing: for the pairs in \cite[Proposition~4.4]{Schilhan2019},
unions of compatible stem and side-condition data give the required
common lower bound. The question here is about that
condition on a given order, rather than the strength of the resulting
forcing axiom.

At an uncountable cardinal, closure and centering control different
families of conditions. Closure gives a lower bound for a short
decreasing sequence. Centering gives a lower bound for a small family
lying in one member of a prescribed cover. Schilhan's special centering
condition asks that these two requirements work together for several
decreasing sequences with the same sequence of cover indices
\cite[Definitions~4.1--4.2]{Schilhan2019}.

We use the convention that smaller conditions are stronger. A set
$C$ in a nonempty partial order $\PP$ is \emph{$\kappa$-linked} if every
subset of $C$ of size less than $\kappa$ has a lower bound in $\PP$.
The lower bound need not belong to $C$. The order is
\emph{$\kappa$-centered} if
\[
 \PP=\bigcup_{i<\kappa}C_i
\]
for $\kappa$-linked sets $C_i$. We call $\PP$ \emph{$<\kappa$-closed}
if every decreasing sequence of length less than $\kappa$ has a lower
bound. This is the closure convention used below.

\begin{definition}\label{def:special}
A $\kappa$-centered cover $(C_i)_{i<\kappa}$ is \emph{special} if the
following holds. Whenever $0<\delta<\kappa$, $a:\delta\to\kappa$,
$0<\mu<\kappa$, and
\[
 (p^\eta_\xi)_{\xi<\delta}\qquad(\eta<\mu)
\]
are decreasing sequences with $p^\eta_\xi\in C_{a(\xi)}$ for every
$\eta<\mu$ and $\xi<\delta$, there is one $q\in\PP$ such that
\[
 q\leq p^\eta_\xi\qquad(\eta<\mu,\ \xi<\delta).
\]
A partial order is \emph{$\kappa$-specially centered} if it has such
a cover.
\end{definition}

At successor length the last conditions of all the sequences already
belong to one linked class, so they have a common lower bound. In particular, if one sets $\kappa=\omega$, all allowed nonempty
lengths are successors and centering is already special. At limit
length there is no last class: individual closure and linkedness need
not fit together. This is the case used in the construction.

Schilhan asked whether a $<\kappa$-closed, $\kappa$-centered order can
fail to be specially centered \cite[remark after Theorem~4.3]{Schilhan2019}.
The question already appears in his thesis
\cite[\S4.3, p.~53]{Schilhan2018}. We give an example in the cardinal
arithmetic setting of the surrounding theorem.

\begin{theorem}\label{thm:main}
Let $\kappa$ be uncountable and suppose that
$\kappa^{<\kappa}=\kappa$. There is a separative atomless partial order
$\PP$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\PP$ is $<\kappa$-closed and $\kappa$-centered;
\item no $\kappa$-centered cover of $\PP$ satisfies
Definition~\ref{def:special}, even with the requirement restricted to
$\mu=2$;
\item $\PP$ has a dense $<\kappa$-closed suborder $D$ of size $\kappa$
that is $\kappa$-specially centered, and $D$ is isomorphic to a dense
suborder of the tree $2^{<\kappa}$ ordered by extension.
\end{enumerate}
\end{theorem}

Here \emph{separative} means that if $u\not\leq v$, there is
$w\leq u$ incompatible with $v$; \emph{atomless} means that every
condition has two incompatible extensions. Part~(iii) is part of the
description of the example. The failure in part~(ii) is a property of
the chosen partial order, and it does not distinguish its forcing
equivalence class from one having special centering.
Corollary~\ref{cor:size} gives the least possible cardinality
of a closed counterpresentation.

Without closure this distinction is elementary. In the Boolean
completion of $2^{<\kappa}$ take disjoint positive elements
$b_n$ ($n<\omega$). The positive tails $\bigvee_{j\geq n} b_j$
decrease to zero, so the positive part of that completion has no
special cover, even for a single chain. Theorem~\ref{thm:main}
keeps closure on both sides: the obstruction is to bounding two
matched sequences, each individually bounded.

Ros{\l}anowski's earlier colouring orders already supply much of the
negative example. Ros{\l}anowski traces the construction to the proof of
\cite[Appendix, Theorem~3.6(1)]{Shelah1998}, making its iterands explicit
in \cite[Definition~2.2]{Roslanowski2018}. They are closed, atomless,
separative and centered.
A conditional argument from Schilhan's theorem, and an unconditional
one using the coding argument below, give instances failing even for
pairs. Section~\ref{sec:old} proves these deductions and gives an
exact test for a fixed colouring. Eskew and Gallart discuss the
dependence of lower bounds on branch data omitted from the natural
small-part cover \cite[remark following Theorem~111]{EskewGallart2026};
this does not by itself decide the existence of \emph{any} special
cover. Every old order has a generalized Cohen factor, yet has density
$\kappa^+$ on every Boolean interval. What distinguishes
Theorem~\ref{thm:main} is that its \emph{entire} counterpresentation
is forcing-equivalent to generalized Cohen forcing, not merely that
its completion contains a Cohen subalgebra.

There is a useful way to see why the dense-suborder issue matters.
Any $<\kappa$-closed order of size at most $\kappa$ can give each
condition a separate cover index. A fixed index sequence then specifies
at most one descending sequence, so special centering follows from
closure alone. We start instead with many distinct chains above
a small dense order. Whatever indices a cover assigns, two of those
chains force a conflict.

There is a strategic two-run requirement in
\cite[Definitions~5.16 and~5.22]{Chapman2026}. It is different from
the condition here: our order actually meets that strategic
requirement. Choose a dense $D$ of size $\kappa$ as in (iii), assign each
$p$ an index for some $d(p)\in D$ below it, and set $d(p)=p$ for
$p\in D$. Equal-index classes are linked. After the forced opening at
the top, Player~I can always choose a member of $D$. If the two plays
have matching indices at all of I's moves, their moves in $D$ coincide;
their common countable chain has a lower bound below every intervening
response of Player~II. By contrast, Definition~\ref{def:special} must
handle arbitrary decreasing chains, not only plays following a strategy.

Chapman's preservation theorem \cite[Proposition~5.23]{Chapman2026}
also clarifies the historical scope of the collapsing iteration in
\cite[Theorem~2.6]{Roslanowski2018}. If every finite stage forced its
next order to satisfy the strategic condition, the countable limit
would satisfy the $\kappa^+$-chain condition, since full support there
is $<\kappa$-support. Hence some finite-stage extension has an
original iterand failing even the arbitrary-pair requirement at
length $\omega$: a cover handling those pairs would bound the
matched first-player chains, hence both plays. One may adjoin a
greatest condition with a separate index. This consistency-level
deduction does not specify a colouring already in the ground model.

Our construction has a decreasing chain for each function in
$\kappa^\kappa$. Short initial segments label additional cones of
conditions below these chains. If a special cover existed, the cover
indices along the chains would predict a function's value at each
nonzero limit from a shorter record. Section~\ref{sec:coding} rules
out this prediction by a countable coding argument. The use of
successor-length labels in Section~\ref{sec:order} makes the
prediction unavoidable.

\section{A coding obstruction}\label{sec:coding}

Throughout the proof, fix an uncountable $\kappa$ with
$\kappa^{<\kappa}=\kappa$. Then $\kappa$ is regular. Indeed, if it were
singular, K\"onig's theorem would give
$\kappa^{\cf(\kappa)}>\kappa$, contradicting the assumption.
Also $\kappa^\omega=\kappa$.
Let $L$ be the set of nonzero limit ordinals below $\kappa$.

\begin{lemma}\label{lem:coding}
There is no function $f:\kappa^\kappa\to\kappa^\kappa$ such that
for all $x,y\in\kappa^\kappa$ and every $\delta\in L$,
\begin{equation}\label{eq:prediction}
 f(x)\restr\delta=f(y)\restr\delta
       \quad\Longrightarrow\quad x(\delta)=y(\delta).
\end{equation}
\end{lemma}

\begin{proof}
The difficulty is that $f(x)$ may depend on the whole of $x$;
choosing $x(\delta)$ successively to defeat the prediction need not
work. Instead we encode successive blocks of coordinates and iterate
the proposed predictor. A first disagreement anywhere in the resulting
countable array will contradict the prediction in the row above.

Suppose $f$ had the stated property. Choose an injection
$e:\kappa^\omega\to\kappa$. For $v\in\kappa^\kappa$, define
$z(v)\in\kappa^\kappa$ by
\[
 z(v)(\delta)=e\bigl((v(\delta+n))_{n<\omega}\bigr)
       \quad(\delta\in L),
\]
and put $z(v)(\xi)=0$ for $\xi\notin L$. Each $\delta+n$ is below
$\kappa$, so the definition is meaningful.

Starting with any $v_0=v\in\kappa^\kappa$, form a countable sequence
of functions by
\[
 v_{n+1}=f(z(v_n))\qquad(n<\omega).
\]
There are at most
$(\kappa^\omega)^\omega=\kappa$ possible lists
\[
 (v_n\restr\omega)_{n<\omega}.
\]
On the other hand, there are at least $2^\kappa>\kappa$ choices for
$v_0$. Choose two distinct starting functions $v_0,w_0$ whose
associated sequences have the same list of restrictions.

Let $\xi$ be the least ordinal at which some pair of corresponding
rows differs:
\[
 \xi=\min\{\alpha<\kappa:
                 v_n(\alpha)\ne w_n(\alpha)\text{ for some }n<\omega\}.
\]
This ordinal exists because $v_0\ne w_0$, and $\xi\geq\omega$ because
the initial lists agree. Write $\xi=\delta+k$, where $\delta$ is a
nonzero limit ordinal and $k<\omega$.
For every $n<\omega$, minimality of $\xi$ gives
\[
 f(z(v_n))\restr\delta
       =v_{n+1}\restr\delta
       =w_{n+1}\restr\delta
       =f(z(w_n))\restr\delta.
\]
Apply \eqref{eq:prediction} to obtain
$z(v_n)(\delta)=z(w_n)(\delta)$. By injectivity of $e$,
$v_n(\delta+k)=w_n(\delta+k)$ for every $n$. This contradicts
the choice of $\xi$.
\end{proof}

The least difference in this proof is taken over all rows at once.
The argument makes no regularity or continuity assumption on $f$.

The obstruction in Lemma~\ref{lem:coding} should also be compared
with classical prediction principles. If $\kappa$ is not a strong
limit, then $2^\mu=\kappa$ for some $\mu<\kappa$ and weak diamond
$\Phi_\kappa$ holds
\cite{DevlinShelah1978}; see also \cite[opening of \S3]{BenNeriaGartiHayut2019}.
Restrict the targets $x$ to binary functions. A putative $f$ defines a
colour of each realized history of length $\delta\in L$, namely its
forced bit $x(\delta)$. Encode each record symbol by $\mu$ bits;
on a club closed under a pairing of $\kappa\times\mu$ with $\kappa$
and its inverse, initial binary codes recover exactly the shorter
records. Weak diamond guesses the history colour stationarily often
on every coded record, contradicting the binary target opposite to
its guessing function. At a strong-limit $\kappa$ a simpler argument
works with the original $\kappa$-valued targets: for each infinite
$\delta\in L$ there are fewer than $\kappa$ histories in
$\delta^\delta$. Choose $x(\delta)$ outside their assigned values
and take a limit point closed under $f(x)$. The row proof above
treats both cases uniformly; its fixed-family use below is separate
from these antecedents.

\section{The partial order}\label{sec:order}

Let $B=\kappa^\kappa$, and let
\[
 T=\{s\in\kappa^{<\kappa}:\lh(s)\text{ is a nonzero successor ordinal}\}.
\]
The elements of $\PP$ are a largest condition $\mathbf1$ and two
disjoint types of conditions:
\[
 p(x,\alpha)\quad(x\in B,\ \alpha<\kappa),
 \qquad q(s,t)\quad(s\in T,\ t\in2^{<\kappa}).
\]
In addition to $u\leq\mathbf1$ for every $u\in\PP$, the order is
specified by the following rules and no others:
\begin{align}
 p(x,\beta)&\leq p(x,\alpha)
                 &&\Longleftrightarrow\quad\beta\geq\alpha,
                 \label{eq:p-order}\\
 q(s,u)&\leq q(s,t)
                 &&\Longleftrightarrow\quad t\subseteq u,
                 \label{eq:q-order}\\
 q(s,t)&\leq p(x,\alpha)
                 &&\Longleftrightarrow\quad
                     s\subseteq x\text{ and }\alpha<\lh(s).
                 \label{eq:mixed-order}
\end{align}
Distinct labels $x$ give incomparable $p$-conditions. Distinct labels
$s$ give disjoint $q$-cones, even when one label extends the other.
Within a $q$-cone only its binary coordinate $t$ can be extended.

Reflexivity and antisymmetry follow from the corresponding properties
of ordinal comparison and string extension. Transitivity within one
type is immediate. For a mixed comparison
$q(s,t)\leq p(x,\beta)\leq p(x,\alpha)$, we have
$\alpha\leq\beta<\lh(s)$ and $s\subseteq x$, so
$q(s,t)\leq p(x,\alpha)$. Extending the binary coordinate of a
$q$-condition leaves the criterion in \eqref{eq:mixed-order} unchanged.
These are all mixed cases, so $\PP$ is a partial order.

\begin{lemma}\label{lem:properties}
The order $\PP$ is $<\kappa$-closed, $\kappa$-centered, atomless and
separative. The set
\[
 D=\{q(s,t):s\in T,\ t\in2^{<\kappa}\}
\]
is dense in $\PP$ and has size $\kappa$.
\end{lemma}

\begin{proof}
Consider a decreasing sequence of length $\lambda<\kappa$.
If every entry is $\mathbf1$, it has a lower bound. If the sequence
never enters $D$ but contains a $p$-condition, all its non-top entries
have one fixed label $x$. Write their indices as $\alpha_\xi$.
Regularity gives $\alpha^*=\sup_\xi\alpha_\xi<\kappa$, and
$p(x,\alpha^*)$ is a lower bound. If the sequence enters $D$, all
subsequent entries lie in one cone, say $q(s,t_\xi)$. The strings
$t_\xi$ increase by extension, and their union $t$ has length less
than $\kappa$. Then $q(s,t)$ bounds the entire sequence, including
the earlier entries. This proves closure.

For every $p(x,\alpha)$, the condition
$q(x\restr(\alpha+1),\varnothing)$ lies below it. A member of $D$ is its own extension in $D$, and
every member of $D$ extends $\mathbf1$. Hence $D$ is dense. Our arithmetic assumption gives
$|T|=\kappa$ and $|2^{<\kappa}|\leq\kappa$, so $|D|=\kappa$.
For $d\in D$, let $C_d=\{u\in\PP:d\leq u\}$. These sets cover
$\PP$, and $d$ is a common lower bound for every subset of $C_d$.
They therefore witness $\kappa$-centering.

Below a $q$-condition, the extensions obtained by adjoining respectively
$0$ and $1$ to its binary coordinate are incompatible. Density of $D$
then proves atomlessness below every condition.

To verify separativity, suppose $u\not\leq v$.
If $u=q(s,t)$ and $v=p(x,\alpha)$, failure of
\eqref{eq:mixed-order} means that the two are already incompatible:
strengthening $u$ cannot change $s$. Two $q$-conditions in distinct
cones are incompatible. Within one cone the usual binary-tree
argument applies: if the two strings are incomparable they are
incompatible, and if the string of $v$ properly extends the string
of $u$, extend the latter with the opposite next bit.

Suppose next that $u=p(x,\alpha)$ and $v=p(y,\beta)$. If $x\ne y$,
choose a successor-length initial segment $s$ of $x$ whose length
exceeds $\alpha$ and the first coordinate where $x$ and $y$ differ.
Then $q(s,\varnothing)\leq u$ is incompatible with $v$. If $x=y$,
the hypothesis is $\alpha<\beta$. Use
$s=x\restr(\alpha+1)$; its length is at most $\beta$, so
$q(s,\varnothing)\leq u$ is incompatible with $v$.

If $u=p(x,\alpha)$ and $v=q(s,t)$, choose a successor-length initial
segment $s'$ of $x$ with $\lh(s')>\alpha$ and $s'\ne s$. The condition
$q(s',\varnothing)\leq u$ is in a different cone and is incompatible
with $v$. Finally, if $u=\mathbf1$ and $v$ is non-top, choose a
one-coordinate label disagreeing with $x(0)$ when $v=p(x,\alpha)$,
or any label different from $s$ when $v=q(s,t)$. A $q$-condition with
that label is incompatible with $v$. Comparisons with $v=\mathbf1$
never satisfy $u\not\leq v$. This exhausts the cases.
\end{proof}

\section{Failure of special centering and the dense suborder}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:properties} proves (i), separativity and atomlessness.
For (ii), it remains to extract the forbidden prediction
\eqref{eq:prediction} from a hypothetical cover. Suppose a cover $(C_i)_{i<\kappa}$ satisfied the special condition
even for pairs of sequences. Choose, for each $x\in\kappa^\kappa$
and $\alpha<\kappa$, an index $f(x)(\alpha)<\kappa$ with
\[
 p(x,\alpha)\in C_{f(x)(\alpha)}.
\]
The cover may overlap; only one index at each condition is chosen.
This defines a map $f:\kappa^\kappa\to\kappa^\kappa$.

Let $\delta<\kappa$ be a nonzero limit, and suppose
$f(x)\restr\delta=f(y)\restr\delta$. The two decreasing sequences
\[
 (p(x,\alpha))_{\alpha<\delta},
 \qquad (p(y,\alpha))_{\alpha<\delta}
\]
have the same sequence of cover indices. By the assumed special
property they have one common lower bound. If $x\ne y$, this lower
bound cannot be the top or a $p$-condition, so it is $q(s,t)$ for some
$s\in T$. The order rules give
\[
 s\subseteq x,\quad s\subseteq y,\quad
 \lh(s)>\alpha\quad\text{for every }\alpha<\delta.
\]
Thus $\lh(s)\geq\delta$. Its length is a successor ordinal whereas
$\delta$ is a limit, so in fact $\lh(s)>\delta$. The strings therefore agree \emph{at} $\delta$, not just below it:
$x(\delta)=s(\delta)=y(\delta)$. The same equality is automatic if $x=y$.
We have obtained exactly the implication forbidden by
Lemma~\ref{lem:coding}. This proves part~(ii).

For part~(iii), the closure argument in Lemma~\ref{lem:properties}
also proves that $D$ is $<\kappa$-closed in its own order. Give each
member of $D$ a separate singleton class. Any two sequences with the
same sequence of singleton indices coincide at every coordinate.
More generally, every family in Definition~\ref{def:special} then
consists of repetitions of one decreasing sequence, and closure
provides its common lower bound. Thus this cover is special.

The order $D$ is a disjoint union of $\kappa$ copies of
$2^{<\kappa}$. Choose a bijection between $T$ and $\kappa$. In the
copy indexed by $\gamma<\kappa$, map a binary string $t$ to
\[
 0^\gamma\mathbin{{}^\frown}\langle1\rangle
          \mathbin{{}^\frown}t.
\]
Ordinal concatenation still gives a string of length less than
$\kappa$. The position of its first $1$ identifies the copy, and the
remaining tail identifies $t$. Strings from distinct copies are
incompatible, while extension within a copy is preserved. The map
is therefore an order isomorphism from $D$ onto the binary strings
containing a $1$. This suborder is dense in $2^{<\kappa}$, since every
string can be extended by a $1$.
\end{proof}

One can shorten the two witnessing chains to a common cofinal
subsequence. If they fail at a limit length $\delta$, take the same
increasing cofinal sequence of indices of length
$\operatorname{cf}(\delta)$ in both. The cover records still agree,
and a common bound for both subsequences would bound both full
chains by monotonicity. In particular, when $\kappa=\omega_1$
under the stated arithmetic hypothesis, each cover fails already
on two chains of length $\omega$. We do not require that fixed
length to witness every larger $\kappa$.

Here is where the construction would break if limit-length labels
were admitted. Two functions can agree below $\delta$ and differ at
$\delta$. Their common initial segment of length exactly $\delta$
would then label a simultaneous lower bound for both initial chains,
without determining either function's value at $\delta$.

\begin{remark}\label{rem:canonical}
The related notion of \emph{canonical lower bounds} asks for a
function assigning a cover index to each short sequence of indices,
so that every decreasing sequence with that record has a lower bound
in the assigned class \cite[Definition~1.7]{FMSS2022}.
For example, Fischer and Switzer verify this condition for a specific
cofinitary-group forcing when its index set has size at most $\kappa$
\cite[Lemma~3.6]{FischerSwitzer2023}. For a fixed $\kappa$-centered
cover it implies special centering:
choose such a lower bound for each of fewer than $\kappa$ sequences,
then use the $\kappa$-linked property of their common assigned class.
For the singleton cover of $D$, a realized record determines just one
chain; choose the index of a lower bound of that chain, and assign
a fixed index to every unrealized record. Thus $D$ even has canonical
lower bounds. Our obstruction rules out such a choice on $\PP$. Part~(iii)
shows why this fact about the given presentation yields no
separation of forcing axioms by itself.
\end{remark}

\section{Comparison with Ros{\l}anowski's colouring orders}\label{sec:old}
Fix any $F\subseteq\kappa^\kappa$ of size $\kappa^+$ as in
\cite[Hypothesis~2.1 and Definition~2.2]{Roslanowski2018}.
An $F$-colouring $H$ assigns a function
$H_x:\kappa\to\kappa^{<\kappa}$ to each $x\in F$. We recall the
order $Q(H)$, reversing the printed order convention.
A condition $(\gamma,e,v,u,h)$ has $\gamma<\kappa$, a closed
$e\subseteq\gamma+1$ with maximum $\gamma$, and a set
$v\in[F]^{<\kappa}$ whose members have distinct restrictions to
$\gamma$. Its function $h:u\to\kappa^{<\kappa}$ has domain
$u=\{x\restr\beta:x\in v,\ \beta\in e\}$. A strengthening
end-extends $e$, enlarges $v$ and $h$, and writes $H_x(\beta)$ on
$x\restr\beta$ for every previously present branch $x$ and every
new level $\beta$. The order is $<\kappa$-closed
\cite[Proposition~2.3]{Roslanowski2018}. Fixing $(\gamma,e,u,h)$
yields a linked class: unite fewer than $\kappa$ branch sets,
append a level separating their union and assign the prescribed values
there. This gives a $\kappa$-centered cover.

\subsection{What follows for the old family}
Some $Q(H)$ already fails the two-sequence test. For $x\in F$, let
$a_H(x,\alpha)$ denote the condition with level $\alpha$,
$e=\alpha+1$, $v=\{x\}$, and $h(x\restr\beta)=H_x(\beta)$
for all $\beta\leq\alpha$. These conditions decrease in $\alpha$.

Suppose that every $Q(H)$ had a cover special for pairs.
Given any family $(v(x))_{x\in F}$ of elements of $\kappa^\kappa$,
let $H_x(\delta)$ be the single-entry sequence coding
$(v(x)(\delta+i))_{i<\omega}$ at each nonzero limit $\delta$,
and the empty sequence otherwise. This is an allowed colouring,
since $\kappa^\omega=\kappa$. Using a cover of $Q(H)$, let
$w(x)(\alpha)<\kappa$ encode both one cover index of $a_H(x,\alpha)$
and $x\restr\alpha$. This uses $\kappa^{<\kappa}=\kappa$,
not just the bound on countable sequences. If
$w(x)\restr\delta=w(y)\restr\delta$ at a nonzero limit, then
$x\restr\delta=y\restr\delta$ and the two chains up to
$\delta$ have a common strengthening. Its closed set contains
every ordinal below $\delta$ and therefore $\delta$ itself.
The new-level extension rule
\cite[Definition~2.2(iii)]{Roslanowski2018}
requires its function to take both values $H_x(\delta)$ and
$H_y(\delta)$ at that same prefix. Thus $v(x)$ and $v(y)$
agree throughout $[\delta,\delta+\omega)$.

Start with $v_0(x)=x$ and apply the construction successively
with $v=v_n$ to obtain $v_{n+1}=w$. The row argument in
Lemma~\ref{lem:coding} now applies on the fixed set $F$:
two distinct branches have the same countable array of initial
$\omega$-blocks, and their least difference across all rows has
the form $\delta+i$ with $\delta$ a nonzero limit and $i<\omega$.
Agreement of each next row below $\delta$ forces agreement of each
preceding row at $\delta+i$, a contradiction. Only existence of
\emph{some} bad colouring is asserted; the covers and colourings
in this recursion are not canonical. 

There is also a conditional argument for a specified nonuniformizable
colouring. Ros{\l}anowski proves that for some colouring no filter
meets the $\kappa^+$ club-uniformization requirements
\cite[Propositions~2.3, 2.5 and remark after Theorem~2.6]{Roslanowski2018}.
Below every condition, varying the first new level gives a
$\kappa$-sized antichain. If $\mathfrak p(\kappa)>\kappa^+$,
Schilhan's theorem therefore rules out a special cover for such an
order \cite[Theorem~4.3]{Schilhan2019}; the local-antichain
hypothesis of the thesis version is also satisfied. Here
$(\kappa^+)^{<\kappa}=\kappa^+$ since each short sequence is
bounded. The next proposition then rules out a pair-cover on the
same order. Without the extra hypothesis, mere nonuniformizability
does not give that conclusion.

\subsection{An exact test for a fixed colouring}
\begin{proposition}\label{prop:fixed}
For a fixed $F,H$ as above the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q(H)$ admits a centered cover special for pairs.
\item There is a map $d:F\to\kappa^\kappa$ such that for all
$x,y\in F$ and every nonzero limit $\delta<\kappa$,
\[
 x\restr\delta=y\restr\delta\quad\text{and}\quad
 d(x)\restr\delta=d(y)\restr\delta
 \quad\Longrightarrow\quad H_x(\delta)=H_y(\delta).
\]
\item $Q(H)$ admits a centered cover with canonical lower bounds
in the sense of Remark~\ref{rem:canonical}.
\item $Q(H)$ admits a special centered cover.
\end{enumerate}
The covers need not be the same.
\end{proposition}
\begin{proof}
For (i)$\Rightarrow$(ii), let $d(x)(\alpha)$ be a cover index of
$a_H(x,\alpha)$. If the two histories and the two prefixes agree
below $\delta$, a common bound of the two matched chains has the
level $\delta$ by closure of its stem. It must write both prescribed
values at the same argument $x\restr\delta=y\restr\delta$.

For (ii)$\Rightarrow$(iii), fix $d$ as in (ii). A template consists
of a stem $(\gamma,e)$ and two partial functions $U,W$. Their
arguments are prefixes at levels in $e$, and prefixes of length
$\gamma$, respectively. The template class consists of all conditions
with this stem, $h\subseteq U$, and
\[
 W(x\restr\gamma)=d(x)\restr\gamma\qquad(x\in v).
\]
Only the sequence \emph{below} $\gamma$ is recorded. Each class
is linked: unite the branch sets of fewer than $\kappa$ members
and their $h$'s, which agree wherever both are defined; append a
level distinguishing the branches and prescribe their values there.
Each condition defines a template by its exact tables, since
its branches have distinct $\gamma$-prefixes. There are at most
$\kappa$ such small templates by $\kappa^{<\kappa}=\kappa$.

For a nonempty short sequence of templates realized by a decreasing
chain, let $\gamma=\sup_i\gamma_i$ and
$e=\bigcup_i e_i\cup\{\gamma\}$. In \emph{each} realizing chain
take the union of the branch sets and the union of the old $h$'s.
Every old level and each branch eventually occur together; any two
branches in this one union occurred together and were distinguished
at some old height. If $\gamma$ was not attained, add
$h(x\restr\gamma)=H_x(\gamma)$ for its branches. This gives that
chain a lower bound with stem $(\gamma,e)$: every added level was
either covered by a later condition of the chain or is the one new
level where the values were just prescribed.

All these lower bounds belong to \emph{one} new template. Form $U$
by uniting their $h$-tables and $W$ by collecting the assignments
$x\restr\gamma\mapsto d(x)\restr\gamma$. For an old argument
shared by two chains, choose a common late index at which the
argument occurs in both; the shared template forces the same
$U$-value. If $x\restr\gamma=y\restr\gamma$ in different branch
unions, then at all sufficiently late common indices the old
$W$-tables give $d(x)\restr\gamma_i=d(y)\restr\gamma_i$.
This yields equality below $\gamma$, whether or not $\gamma$
was attained. It proves $W$ single-valued and, for a genuinely new
limit height, (ii) also proves $U$ single-valued there. These
template tables need not have size less than $\kappa$; the branch set
of each chosen lower bound does.

Starting with the small templates, close under this operation for
$\kappa$ stages, taking unions at limits and using a fixed nonempty
class for unrealized or empty records. Each stage has at most
$\kappa$ templates, and regularity bounds the appearance stages of
any short sequence from the final family. Thus this family is closed
under the operation. Indexing it by $\kappa$, assign to each record
the index of its new template. Every realizing chain has a lower
bound in the assigned class, even when some input labels were
themselves introduced during closure. This proves (iii).
Finally (iii)$\Rightarrow$(iv) is Remark~\ref{rem:canonical},
and (iv)$\Rightarrow$(i) is immediate.
\end{proof}

In fact the decoder in (ii) need initially work only on a club.
Suppose a record $d$, a club $C\subseteq\kappa$ and cutoffs
$\xi_x<\kappa$ satisfy (ii) at $\delta\in C$ above both
$\xi_x,\xi_y$. For $\alpha<\kappa$ let $\theta_x(\alpha)$ be the
least member of $C$ above $\max\{\alpha,\xi_x\}$. Let $d'(x)(\alpha)$
code $d(x)(\alpha)$ together with $H_x\restr(\theta_x(\alpha)+1)$
as one ordinal below $\kappa$, using $\kappa^{<\kappa}=\kappa$.
Consider equal $d'$-records and equal branch prefixes below a nonzero
limit $\delta$. On $C$ above both cutoffs use the original decoder.
If one cutoff is at least $\delta$, its record at $0$ includes its
$\delta$-colour; equality of the records includes equality of the
coded domains. Otherwise, for $\delta\notin C$, closedness gives
some $\alpha<\delta$ with $C\cap(\alpha,\delta]=\varnothing$.
The records at $\alpha$ then include both $\delta$-colours. This
proves (ii) everywhere. In particular, if $Q(H)$ has no pair-special
cover, then for \emph{every} fixed $d$ the levels witnessing a
failure of its test form a stationary set: otherwise some club
would miss all failures. The two offending branches may vary with
the level.

At a successor $\kappa$ there is even one infinite regular
$\theta<\kappa$ such that every $d$ has stationarily many failure levels
of cofinality $\theta$, provided $Q(H)$ has no pair-special cover.
Otherwise choose for each such $\theta$ a record $d_\theta$ and a
club avoiding all its failures of cofinality $\theta$. There are
fewer than $\kappa$ possible $\theta$, so code all the
$d_\theta(x)(\alpha)$ together in one ordinal below $\kappa$ at
each $\alpha$. This combined record works on the intersection of
the clubs: at $\delta$ use $d_{\operatorname{cf}(\delta)}$.
The preceding club argument gives a global record, a contradiction.
For any centered cover take its indices on the singleton-branch
conditions $a_H(x,\alpha)$ as the record. At a failure level of
cofinality $\theta$, restrict the two chains to the same cofinal
$\theta$-sequence; a common bound would still have to write two
different colours at that level. Thus the same length $\theta$
defeats every cover, although the branches may vary.

An eventual club uniformizer $h$ for $H$ gives the club-restricted
test with constant record, since its output at $\delta$ depends
only on $x\restr\delta$. Hence $Q(H)$ then has a canonical cover.
Under $\mathfrak p(\kappa)>\kappa^+$ the conditional argument in
the previous subsection gives the converse.

The converse need not hold in general. Suppose
$2^\kappa<2^{\kappa^+}$. For any tag assignment $t:F\to 2$, set
$H_x(\alpha)=\langle t(x)\rangle$ for all $\alpha$.
The constant sequence with value $t(x)$ gives the required $d(x)$.
But a single ground-model function on short prefixes can eventually
read at most one such tag assignment on a club: if it reads two,
intersect the witnessing clubs and, on each branch, take a level
beyond both cutoffs. There are only $2^\kappa$ candidate functions
and $2^{\kappa^+}$ tag assignments. Thus some nonuniformizable
colourings nevertheless give orders with canonical lower bounds.

\subsection{A one-column Cohen factor, not the one-column forcing}
In fact each old order is separative. Suppose $d$ does not strengthen
$p$. Incomparable closed stems cannot have a common end-extension.
If the stem of $d$ is a proper initial segment of that of $p$, append
a single level beyond the height of $p$ to the stem of $d$, skipping
the first new level of $p$. If the stem of $d$ end-extends that of $p$
but $d$ omits a branch $x$ of $p$, add $x$ at a new level $\rho$
above both heights, where its prefix differs from those of all the
branches of $d$. Assign $x\restr\rho$ a value different from
$H_x(\rho)$, permitted since $x$ was absent from $d$. This prevents
compatibility with $p$. In the remaining case
all required branches and levels of $p$ are present; a failure of
extension is then an already fixed disagreement of the functions or
of the new-level prescriptions, also incompatible. Every condition
has incompatible extensions obtained by varying its first new level,
so these orders are atomless as well.

Every positive interval of $\RO(Q(H))$ has order density
$\kappa^+$. Here $\RO$ denotes the Boolean completion. Fix a
condition $p_0$ below the unit of the interval. For each $x\in F$
choose $p_x\leq p_0$ containing $x$: choose a fresh level
separating all the branches, retain the old function, and extend
it on missing arguments. A condition $q$ omitting $x$ cannot
satisfy $[q]\leq[p_x]$ in the completion. Indeed extend $q$ at a
fresh level $\rho$ above both heights separating $x$ from its
branches, add $x$, and give $x\restr\rho$ a value different from
$H_x(\rho)$. This is allowed because $x$ is new to $q$; it is
incompatible with $p_x$, to which $x$ is not new. For each member
of a Boolean dense set below $[p_0]$ choose a condition below it.
Their branch sets must cover $F$, since some member is below each
$[p_x]$. Thus the interval has density at least $\kappa^+$, and the
reverse bound follows from $|Q(H)|=\kappa^+$
\cite[Proposition~2.3]{Roslanowski2018}. This excludes equivalence to
the one-column $\kappa$-Cohen order; it is not a classification of
higher-density Cohen products.

Nevertheless every old order has a $\kappa$-Cohen factor. Project
$(\gamma,e,v,u,h)$ to its closed bounded stem $e$, ordered by
end-extension. Every stem is realized with $v=\varnothing$; every
end-extension lifts with the old $v$, prescribing the new values
on distinct branch prefixes above $\gamma$. To see that stem forcing
is $\kappa$-Cohen, enumerate each stem increasingly and continuously.
The first entry and entries at successor positions are free choices
from sets of size $\kappa$; limit-position entries are forced
suprema. Restrict densely to stems ending in a free position.
Fixed bijections with the available tails identify this dense order
with nonempty successor-length strings over $\kappa$. In turn,
coding each symbol $\xi$ by $0^\xi{}^\frown\langle1\rangle$
gives a dense embedding in $2^{<\kappa}$: a string ending in $1$
is parsed uniquely into successive such blocks. Thus the old order
has the Cohen forcing as a complete factor, but its Boolean
completion, even on a positive interval, cannot be the Cohen
completion of density $\kappa$.

\begin{corollary}\label{cor:size}
The counterpresentation of Theorem~\ref{thm:main} can be chosen
of size $\kappa^+$, and no smaller closed counterpresentation exists.
\end{corollary}
\begin{proof}
Choose $F$ of size $\kappa^+$ and an $H$ with no pair-special cover
as above. For each $x\in F$ let $b_x(\alpha)<\kappa$ code the pair
$(x(\alpha),H_x(\alpha))$ injectively, possible since
$\kappa^{<\kappa}=\kappa$. Use just the distinct $b_x$ as the labels
of the $p$-conditions in Section~\ref{sec:order}, retaining every
$q$-cone. Closure, separativity, atomlessness and the dense suborder
are unchanged: every separating witness in that proof is in a
$q$-cone or on a branch already present. A pair-special cover would
again provide a record for each $b_x$ whose restriction below every
nonzero limit $\delta$ determines $b_x(\delta)$. These records as
functions of $x$ satisfy Proposition~\ref{prop:fixed}(ii), since they
determine $H_x(\delta)$ even without being given $x\restr\delta$.
This contradicts the choice of $H$. The resulting order has size
$\kappa^+$. On a closed order of size at most $\kappa$, the singleton
cover is special.
\end{proof}

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical research investigations directed by the author. OpenAI's GPT-6 Pro was used in earlier manuscript preparation, and GPT-6.2 Astra was used in further literature review and revision.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}